\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[skip=0.45\baselineskip,indent=0pt]{parskip}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A (1/2+c)n Lower Bound for Queen Domination},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\title{A $(1/2+c)n$ Lower Bound for Queen Domination}
\author{Samuel Korsky}
\date{November 30, 2026}

\begin{document}
\maketitle

\medskip

\begin{abstract}
\noindent Suppose every square of an $n\times n$ chessboard contains a queen or shares a row, column, or diagonal with one. Answering a question of Kong, we prove that for some absolute constant $c>0$ and all sufficiently large $n$, every such placement has at least $(1/2+c)n$ queens.
\end{abstract}

\section{Introduction}

A queen covers its own square and every square on its row, column, and two diagonals. A placement \emph{dominates} the board if its queens cover every square. Five queens suffice on the usual $8\times8$ board, and four do not. Queens may attack one another. Let $Q_n$ be the graph whose vertices are the squares of an $n\times n$ board, with two squares joined whenever they share a row, column, or diagonal. Its \emph{domination number} $\gamma(Q_n)$ is the minimum number of queens in a dominating placement.

\begin{theorem}\label{thm:main}
There are constants $c>0$ and $n_0$ such that $\gamma(Q_n)\ge(1/2+c)n$ for every $n\ge n_0$.
\end{theorem}

De Jaenisch gave placements on boards of side at most eight. Rouse Ball summarized his work in 1892, and Ahrens collected many early constructions in 1910 \cite{jaenisch,ow}. Raghavan and Venkatesan \cite{rv}, and independently Spencer as recorded by Weakley \cite{weakley22}, proved $\gamma(Q_n)\ge(n-1)/2$. Equality occurs only for $n=3,11$ \cite{weakley02,fw}. Many finite boards nevertheless come close. For example, $\gamma(Q_{4k+1})=2k+1$ for $1\le k\le32$ \cite{ow}. Theorem~\ref{thm:main} rules out that formula for all sufficiently large $k$.

Kong used a placement of $111$ queens on a board of side $221$ to obtain $\gamma(Q_n)\le(112/221)n+O(1)$, where the error term is bounded independently of $n$. An \emph{orthodox} placement has a queen in every column of one parity and in every row of a possibly different parity. Kong proved that every orthodox dominating placement has more than $(1/2+1/80000)n-2$ queens for $n\ge400001$. He asked whether a fixed improvement over the coefficient $1/2$ holds for all dominating placements \cite[Theorem~2.3 and Section~11]{kong}. Our proof leaves $c$ unspecified.

A line is \emph{occupied} if it contains a queen. For a square in column $x$ and row $y$, the number $x+y$ identifies one diagonal because it is constant along that diagonal. Likewise $x-y$ identifies the other. We call these numbers the \emph{sum label} and the \emph{difference label}. The column and row labels are simply $x$ and $y$. Karandikar and Dutta solved the covering problem in which the four families of lines can be chosen separately \cite{kd}. Here the four lines contributed by a queen must meet at its square.

Suppose $q$ queens dominate boards of increasing side $n$ with $q/n\to1/2$. Counting squares on the boundary of the rectangle spanned by the empty rows and columns shows that, in each direction, the fraction of queens sharing a line tends to zero. Kong's bound excludes orthodox placements for large $n$. For the remaining placements, we group labels by their remainders modulo a common integer and scale them by $1/n$. The boundary count becomes exact in the limit. Moving the rectangle's edges then forces the sums and differences into intervals too short to be compatible with the spacing of the occupied rows and columns.

\section{The boundary count}
\label{sec:boundary}

Number the columns and rows by $I_n=\{0,\ldots,n-1\}$. Let $A,B$ be the sets of empty column and row numbers, and $S,D$ the sets of occupied sum and difference labels. A square $(x,y)\in A\times B$ needs diagonal coverage, so $x+y\in S$ or $x-y\in D$. 

\begin{lemma}[Boundary count]\label{lem:frame}
If diagonals of slopes $1$ and $-1$ cover $E\times F$ for nonempty finite integer sets $E,F$, then at least $|E|+|F|-2$ diagonals are needed.
\end{lemma}
\begin{proof}
When both sets contain at least two points, the smallest axis-parallel rectangle enclosing $E\times F$ has $2|E|+2|F|-4$ points of that grid on its boundary, at most two per diagonal. If either set is a singleton, each diagonal covers at most one point. This is the perimeter argument of \cite[Lemma~4.1]{kd}.
\end{proof}

For a placement of $q<n$ queens, both $A$ and $B$ are nonempty, so
\begin{equation}\label{eq:fourlines}
 (n-|A|)+(n-|B|)+|S|+|D|\ \ge\ 2n-2 .
\end{equation}
Each term counts occupied lines in one direction and is at most $q$. This gives $q\ge(n-1)/2$, which also holds for $q\ge n$.

If Theorem~\ref{thm:main} were false, this lower bound would give a sequence of dominating placements with $n\to\infty$ and $q/n\to1/2$. Take limits along this sequence or a subsequence. By \eqref{eq:fourlines}, the four line counts together fall short of $4q$ by only $o(n)$. Thus
\begin{equation}\label{eq:saturation}
 |W|=n/2+o(n)\qquad (W\in\{A,B,S,D\}).
\end{equation}
In a direction with $L$ occupied lines, counting one label per queen gives $q-L=o(n)$ repetitions beyond the first copy of each label. At most $2(q-L)$ queens share such a line, since a line with $t\ge2$ queens contributes $t-1$ to $q-L$.

Kong's bound shows that the placements in this sequence are eventually \emph{nonorthodox}. Equivalently, $A$ or $B$ contains both even and odd numbers.

\section{Equality in the limiting boundary count}
\label{sec:continuum}

After scaling by $1/n$, the even and odd column numbers both become dense in $[0,1]$. To retain such distinctions, group the labels by their remainders modulo a positive integer $M$. Write $\Z/M\Z$ for the set of residue classes. Class $i$ is the arithmetic progression $i+M\Z$. For $W\in\{A,B,S,D\}$, give each $k\in W$ in class $i$ a \emph{cell} of length $M/n$ starting at $k/n$. Their union is
\begin{equation}\label{eq:cells}
 W_{n,i}=\bigcup_{\substack{k\in W\\ k\equiv i\pmod M}}
             \left[\frac{k}{n},\frac{k+M}{n}\right).
\end{equation}
The cells within a residue class are disjoint. For a measurable set $G\subset\R$, write $|G|$ for its length (Lebesgue measure) and $\ind_G$ for its indicator, equal to $1$ on $G$ and $0$ elsewhere. The \emph{symmetric difference} $G\triangle H$ consists of the points in exactly one of $G,H$. Its length is the $L^1$ distance $\|\ind_G-\ind_H\|_1$, where $\|g\|_1=\int_\R |g(t)|\,dt$. Sets at distance zero agree almost everywhere and are identified.

For quadruples of sets, add the four corresponding distances. A sequence of random quadruples $Z_n$ \emph{converges in law} to $Z$ if, for every bounded continuous function $\phi$ in this metric, the expectations satisfy $\E\left[\phi(Z_n)\right]\to\E\left[\phi(Z)\right]$. In the next lemma the placement is fixed and only the residues are random.

\begin{lemma}[Limit along progressions]\label{lem:progressions}
For some steps $M=M_n=o(n)$, choose independent uniform residues $I,J$ modulo $M$, taking $I+J$ and $I-J$ modulo $M$ as well. Along a subsequence, $(A_{n,I},B_{n,J},S_{n,I+J},D_{n,I-J})$ converges in law to $(E,F,U,V)$. The sets $E,F,U$ are pairwise independent, meaning that any two are independent. With probability one, all four are bounded measurable sets of length $1/2$ and
\begin{equation}\label{eq:cover}
 x+y\in U\quad\text{or}\quad x-y\in V
 \qquad\text{for almost every }(x,y)\in E\times F.
\end{equation}
\end{lemma}

The appendix proves Lemma~\ref{lem:progressions}. For the geometric argument, the mean of a bounded set $G$ of positive length is the mean of its uniform distribution, $|G|^{-1}\int_G t\,dt$.

\begin{lemma}[Equality on the boundary]\label{lem:real}
Let $E,F,U,V\subset\R$ be bounded measurable sets of length $1/2$ satisfying \eqref{eq:cover}. Then $U$ and $V$ agree almost everywhere with intervals. If their centres are $s,d$, the uniform distributions on $E$ and $F$ have means $(s+d)/2$ and $(s-d)/2$, respectively.
\end{lemma}
\begin{proof}
Let $[a,b]$ and $[c,t]$ be the smallest closed intervals containing $E$ and $F$, respectively, up to sets of length zero. At height $y$, the number of covering diagonals through $(x,y)$ is $H_y(x)=\ind_U(x+y)+\ind_V(x-y)$. Fubini's theorem gives $H_y\ge\ind_E$ almost everywhere for almost every $y\in F$. The \emph{essential support} of $F$ consists of the points whose every neighbourhood meets $F$ in positive measure. Since $H_y$ varies continuously with $y$ in $L^1$ by continuity of translations, the inequality extends to this support, including $c$ and $t$. The same argument applies at the vertical edges $a,b$.

Integrate along all four edges using $dx$ or $dy$. The lower bound is $2(|E|+|F|)=2$. Each label varies at unit speed along an edge, and apart from the finitely many labels at corners, each diagonal meets the boundary at most twice. The upper bound is therefore $2(|U|+|V|)=2$. Equality forces the covering count to equal $\ind_E$ almost everywhere on each horizontal edge and $\ind_F$ almost everywhere on each vertical edge. Almost every sum label in $U$ and difference label in $V$ also corresponds to a diagonal meeting the rectangle.

On the bottom edge write $f(x)=\ind_U(x+c)$ and $g(x)=\ind_V(x-c)$. Then $f+g=\ind_E$ on $[a,b]$ almost everywhere. Choose $h\downarrow0$ with $c+h$ in the essential support of $F$. At each such height,
\[
 f(x+h)+g(x-h)\ \ge\ f(x)+g(x)\quad\text{for almost every }x\in[a,b].
\]
Integrate on $[p,q]\subset(a,b)$, choosing endpoints where the one-sided averages of $f,g$ on shrinking intervals tend to their values. The Lebesgue differentiation theorem permits almost every choice of endpoints. Divide by $h$ and let $h\downarrow0$. The two differences of integrals give $f(q)-f(p)$ and $g(p)-g(q)$, so $f-g$ is nondecreasing on a set of full measure. The indicators are disjoint almost everywhere, giving $f=(f-g)_+$, where $u_+=\max\{u,0\}$. Thus $\ind_U$ is nondecreasing in the sum label along the bottom edge, up to a set of length zero.

Interchanging $x,y$ gives the same conclusion on the left edge (with $V$ reflected). Reversing both coordinates shows that $\ind_U$ is nonincreasing in the sum label on the top and right edges. The increasing ranges together run from $a+c$ to $\max\{b+c,a+t\}$. The decreasing ranges run from $\min\{b+c,a+t\}$ to $b+t$. These ranges meet or overlap, so the sums for which $\ind_U=1$ form a single interval up to a set of length zero (Figure~\ref{fig:edges}). Replacing $y$ by $-y$ interchanges the two diagonal families and proves the same assertion for $V$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,baseline]
  \draw[black!50] (0,0) rectangle (4.6,1.35);
  \draw[->,thick] (1.5,0) -- (3.1,0);
  \draw[->,thick] (3.1,1.35) -- (1.5,1.35);
  \draw[->,thick] (0,.28) -- (0,1.04);
  \draw[->,thick] (4.6,1.04) -- (4.6,.28);
  \node[left] at (0,0) {$a+c$};
  \node[left] at (0,1.35) {$a+t$};
  \node[right] at (4.6,0) {$b+c$};
  \node[right] at (4.6,1.35) {$b+t$};
\end{tikzpicture}
\caption{Each corner shows its sum $x+y$. Along each arrow, $\ind_U(x+y)$ is nondecreasing up to a set of length zero.}
\label{fig:edges}
\end{figure}

Set $x_0=(s+d)/2$ and $y_0=(s-d)/2$. Both diagonal intervals have radius $1/4$, so \eqref{eq:cover} becomes
\[
 \bigl|\,|x-x_0|-|y-y_0|\,\bigr|\le1/4
 \quad\text{almost everywhere on }E\times F .
\]
Let $[\ell_E,h_E]$ be the smallest closed interval containing $|x-x_0|$ for almost every $x\in E$, and define $[\ell_F,h_F]$ similarly using $|y-y_0|$ on $F$. Products of sets near opposite extremes give $h_E-\ell_F\le1/4$ and $h_F-\ell_E\le1/4$. The set of $x$ with $\ell_E\le |x-x_0|\le h_E$ consists of two reflected intervals of total length $2(h_E-\ell_E)$. It contains $E$ up to a set of length zero, so $h_E-\ell_E\ge1/4$. Likewise $h_F-\ell_F\ge1/4$. Adding the inequalities forces both widths to equal $1/4$. Hence $E$ fills its two reflected intervals almost everywhere and has mean $x_0$. Similarly $F$ has mean $y_0$.
\end{proof}

The sets $E$ and $F$ can each consist of two intervals. For example, take $E=F=[-a-1/4,-a]\cup[a,a+1/4]$ with $a>0$, and $U=V=[-1/4,1/4]$. Pairs of the same sign use a difference and pairs of opposite signs use a sum.

\section{The variance contradiction}
\label{sec:variance}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:real} to the sets from Lemma~\ref{lem:progressions}. Let $e,f$ be the means of $E,F$, and let $s,d$ be the centres of $U,V$. Then $s=e+f$ and $d=e-f$. The variables $e,f,s$ are pairwise independent since each depends on its corresponding set. The covariance $\Cov(Z,T)$ is the mean product of the deviations of $Z,T$ from their respective means, and $\Var(Z)=\Cov(Z,Z)$ is the variance. Independence gives zero covariance, so
\[
 \Var(e)=\Cov(e,s)-\Cov(e,f)=0,\qquad
 \Var(f)=\Cov(f,s)-\Cov(f,e)=0 .
\]
Both diagonal intervals therefore have fixed centres and fixed length with probability one.

Choose a queen uniformly and let $X_n,Y_n$ be its coordinates divided by $n$. For $W=S$ or $D$ and any continuous $\psi$ on $[-2,3]$, write $\E_i\left[\,\cdot\,\right]$ for the average over a uniform residue $i$ modulo $M$. Averaging the cells gives
\begin{equation}\label{eq:test}
 \E_i\left[\int_{W_{n,i}}\psi(t)\,dt\right]
 =\frac1M\sum_{k\in W}\int_{k/n}^{(k+M)/n}\psi(t)\,dt
 =\frac1n\sum_{k\in W}\psi(k/n)+o(1).
\end{equation}
The last error tends to zero by uniform continuity and $M/n\to0$. The integral depends continuously on the indicator in $L^1$ and is bounded, so its expectation tends to the integral over the fixed limiting interval. Counting repeated labels adds $o(n)$ bounded terms by \eqref{eq:saturation}. As $n/q\to2$, each of the scaled diagonal labels $X_n+Y_n$ and $X_n-Y_n$ of the chosen queen converges in law to the uniform distribution on its interval of length $1/2$. Their variances both tend to $1/48$ by boundedness.

Now take the $L$ distinct occupied columns $t_1<\cdots<t_L$, with mean $\bar t$. The spacing $t_j-t_i\ge j-i$ gives
\[
 \sum_{i=1}^L(t_i-\bar t)^2
 =\frac1L\sum_{i<j}(t_j-t_i)^2
 \ge\frac1L\sum_{i<j}(j-i)^2=\frac{L(L^2-1)}{12}.
\]
In computing $\Var(X_n)$, keep one queen per occupied column. The retained squared deviations are minimized at their own mean, so $\Var(X_n)\ge L(L^2-1)/(12qn^2)$. Both $L/n$ and $q/n$ tend to $1/2$, giving $\liminf\Var(X_n)\ge1/48$. The rows give the same bound for $Y_n$. But in the identity
\[
 \Var(X_n+Y_n)+\Var(X_n-Y_n)=2\Var(X_n)+2\Var(Y_n)
\]
the left side tends to $1/24$ and the right side has lower limit at least $1/12$. This excludes the assumed sequence. By the boundary bound, $\liminf_{n\to\infty}\gamma(Q_n)/n>1/2$, as claimed.
\end{proof}

\clearpage
\appendix
\section{From arithmetic progressions to measurable sets}
\label{sec:progressions}

We prove Lemma~\ref{lem:progressions} for the nonorthodox sequence of Section~\ref{sec:boundary}. First we count the labels in a typical residue class. We then find a common step along whose progressions small shifts change few labels. These estimates give the limiting sets and their covering property.

\subsection{Counting labels in residue classes}
\label{subsec:balance}

\begin{lemma}\label{lem:balance}
Let $m=m_n$ be any positive integers with $m=o(n)$. For $W\in\{A,B,S,D\}$ set $w_i=(m/n)|\{k\in W:k\equiv i\pmod m\}|$. Then
\[
 \frac1m\sum_{i\in\Z/m\Z}|w_i-1/2|\ \longrightarrow\ 0 .
\]
\end{lemma}
\begin{proof}
Work modulo $m$ in $G=\Z/m\Z$. Write $a_i,b_j,s_t,d_t$ for the scaled counts in the lemma for $A,B,S,D$, respectively. Each list has mean $1/2+o(1)$. By their integer ranges, column and row counts are at most $1+o(1)$ and diagonal counts at most $2+o(1)$. Put $P=\{i:a_i>0\}$, $R=\{j:b_j>0\}$, $p=|P|/m$, and $r=|R|/m$. Then $p,r\ge1/2-o(1)$. Applying the boundary count to the empty columns in class $i$ and empty rows in class $j$ gives
\begin{equation}\label{eq:resrect}
 a_i+b_j\le s_{i+j}+d_{i-j}+2m/n
 \qquad (i\in P,\ j\in R).
\end{equation}

Set addition and subtraction act element by element, as in $t-P=\{t-u:u\in P\}$ and $P-R=\{u-v:u\in P,v\in R\}$. For fixed $t$, the numbers of pairs in $P\times R$ with sum or difference $t$ are $|(t-P)\cap R|$ and $|(P-t)\cap R|$. Set
\[
 \alpha_t=\frac{|(t-P)\triangle R|}{m},\qquad
 \beta_t=\frac{|(P-t)\triangle R|}{m}.
\]
Dividing the two pair counts by $m$ gives $(p+r-\alpha_t)/2$ and $(p+r-\beta_t)/2$. Sum \eqref{eq:resrect} over $P\times R$ and divide by $m^2$. Its left side is $(p+r)/2+o(1)$. Using the means of $s,d$ on the right gives
\begin{equation}\label{eq:defect}
 \frac1m\sum_t(s_t\alpha_t+d_t\beta_t)=o(1).
\end{equation}
Choose a positive threshold tending to zero slowly enough that the left side divided by the threshold still tends to zero. Let $G_S$ and $G_D$ be the sets of residues where $\alpha_t$ and $\beta_t$, respectively, are below this threshold. Then $\sum_{t\notin G_S}s_t=o(m)$ and $\sum_{t\notin G_D}d_t=o(m)$. Since each list has total $m(1/2+o(1))$ and entries at most $2+o(1)$, each of $G_S,G_D$ contains at least $m/5$ residues for large $n$.

For $t,t'\in G_S$, the sets $t-P$ and $t'-P$ each differ from $R$ on $o(m)$ residues, uniformly in the pair. The triangle inequality gives $|(P+t-t')\triangle P|=o(m)$. Using $P-t,P-t'$ gives the same conclusion for $t,t'\in G_D$. Let $T=(G_S-G_S)\cup(G_D-G_D)$ and let $H$ be the subgroup generated by $T$. Since $0\in T$ and $T=-T$, $H$ consists of all finite sums of elements of $T$. In fact, every $h\in H$ is a sum of at most $15$ such elements. On a shortest path from $0$ to $h$ in steps from $T$, the translates $v+T$ at every third vertex $v$ are disjoint, since any overlap would shorten the path. Each has size $|T|\ge m/5$. At most five fit. Hence
\[
 \sup_{h\in H}|(P+h)\triangle P|=o(m).
\]

If $H\ne G$, each of $G_S,G_D$ lies in one translate (coset) of $H$, since its differences lie in $H$. Choose a prime $\ell$ dividing the number of cosets $m/|H|$. The elements of $H$ are multiples of $m/|H|$ in $\Z/m\Z$, so each coset fixes a residue modulo $\ell$. By \eqref{eq:defect} and the threshold choice, only $o(n)$ distinct sum and difference labels lie outside their respective cosets. Repeats cost $o(n)$ occurrences. Thus all but $o(n)$ queens have fixed sum and difference residues modulo $\ell$. For odd $\ell$, adding the residues fixes $2x$ and hence $x\bmod\ell$. This permits at most $n/3+O(1)+o(n)$ occupied columns, contrary to \eqref{eq:saturation}.

For $\ell=2$, a fixed sum residue would put almost all queens on one colour, since the parity of $x+y$ determines the colour of square $(x,y)$. Suppose $A$ contains both parities. Choose at least $|B|/2$ empty rows of one parity. Their intersections with one empty column have one colour and all require diagonal coverage. A queen of that colour covers at most two of them. Using an empty column of each parity gives at least $|B|/4$ queens of each colour. If $A$ contains just one parity, $B$ contains both by nonorthodoxy, and exchanging rows and columns gives at least $|A|/4$ queens of each colour. Thus $H=G$ for large $n$.

Averaging $|(P+h)\triangle P|/m$ over $G$ now gives $2p(1-p)=o(1)$. Since $p\ge1/2-o(1)$, we have $p\to1$, and $|p-r|\le\alpha_t=o(1)$ for $t\in G_S$, so $r\to1$. For $i\in P$, summing \eqref{eq:resrect} over $j\in R$ and dividing by $m$ gives $r a_i+1/2+o(1)\le1+o(1)$. Hence $a_i\le1/2+o(1)$ uniformly. Its mean tends to $1/2$, which proves the claim for $A$. Exchanging the two coordinates proves it for $B$.

Choose $i,j$ independently and uniformly in $G$, and put $K=i+j$, $L=i-j$. Expectations in this paragraph are over this choice of residues. Equation~\eqref{eq:resrect} and the estimates for $a_i,b_j$ give $\E\left[(1-s_K-d_L)_+\right]=o(1)$, since the probability that $(i,j)$ lies outside $P\times R$ tends to zero. The mean of $s_K+d_L$ tends to $1$, so $\E\left[|s_K+d_L-1|\right]=o(1)$. For odd $m$, $K,L$ are independent and uniformly distributed on $G$. For even $m$ their pair is uniform on the pairs of equal parity, each of which arises from exactly two choices of $(i,j)$. Within either common parity, $K,L$ are therefore independent and uniform.

Let $C$ record this common parity when $m$ is even, and give $C$ a single value when $m$ is odd. The conditional expectation $\E\left[d_L\mid C\right]$ is the mean of $d_L$ within the chosen class. The class means of $s_K$ and $d_L$ differ by $o(1)$. For even $m$ this follows by counting queens of the specified colour with their sum label and with their difference label, with only $o(n)$ repeat occurrences in either family. For odd $m$ it follows from the overall means. Since the two means in each class sum to $1+o(1)$, both are $1/2+o(1)$. Conditional independence and Jensen's inequality give
\[
 \E\left[\left|s_K+\E\left[d_L\mid C\right]-1\right|\right]
 \le \E\left[|s_K+d_L-1|\right]=o(1).
\]
This proves the claimed estimate for $S$, and interchanging the roles of $s_K$ and $d_L$ proves it for $D$.
\end{proof}

\subsection{A common step for small translations}
\label{subsec:step}

For a finite integer set $W$, its translate by $h$ is $W+h=\{k+h:k\in W\}$. Let $\Delta_h W=|(W+h)\triangle W|$, the number of integers whose membership changes under the shift. Let $k$ be the largest integer with $k!\le\sqrt n$, and set $m=k!$ and $M=2m$. The factor $m$ handles the row and column labels. The factor two enters when we pass to diagonals.

\begin{lemma}\label{lem:step}
For every integer sequence $h=h_n$ with $M\mid h$ and $|h|=o(n)$, we have $\Delta_h W=o(n)$ for $W=A,B,S,D$.
\end{lemma}
\begin{proof}
First take $w=\ind_A$ or $\ind_B$ and shifts $m\mid h$ with $|h|=o(n)$. Regard the labels as residues modulo $N=8n$ and extend the indicators by zero elsewhere. All board labels lie between $-n$ and $2n$, so distinct labels remain distinct modulo $N$ even over the range enlarged by the shifts below. With $e(u)=\exp(2\pi\mathrm{i}u)$, the Fourier coefficient of $w$ at frequency $\theta$ is
\[
 \widehat w(\theta)=N^{-1}\sum_x w(x)e(-x\theta),\qquad
 \theta\in\{0,1/N,\ldots,(N-1)/N\}.
\]
On this group we use the inner product $\langle f,g\rangle=N^{-1}\sum_x f(x)\overline{g(x)}$ and the squared norm $\|w\|_2^2=\langle w,w\rangle$. With this normalization, Parseval's identity gives $\|w\|_2^2=\sum_\theta|\widehat w(\theta)|^2$.

\emph{Frequencies.} We claim that
\begin{equation}\label{eq:frequency}
 \max_\theta |\widehat w(\theta)|\,|1-e(h\theta)|^2=o(1).
\end{equation}
Choose an integer $Q=o(n)$ so large that $\max\{|h|,n/k\}=o(Q)$. Dirichlet's approximation theorem gives each $\theta$ a reduced fraction $u/v$ with $1\le v\le Q$ and $|\theta-u/v|\le1/(vQ)$. If $v\le k$, then $v\mid h$, so $|1-e(h\theta)|=O(|h|/Q)=o(1)$. If $v>k$, then $n|\theta-u/v|\le n/(kQ)=o(1)$. Replacing $\theta$ by $u/v$ in the finite sum over $I_n$ defining $\widehat w$ costs $o(1)$. Using the same finite sum to define $\widehat w(u/v)$ and grouping by residues gives
\[
 \widehat w(u/v)=\frac{n}{Nv}\sum_{i=0}^{v-1}(w_i-1/2)e(-iu/v),
\]
where $w_i$ are the scaled counts of Lemma~\ref{lem:balance} for modulus $v$. The constant $1/2$ contributes zero because $\sum_{i=0}^{v-1}e(-iu/v)=0$ for nonintegral $u/v$. The average of $|w_i-1/2|$ tends to zero uniformly over $v\le Q$, since choosing a worst modulus at each $n$ still gives a sequence $o(n)$. This proves \eqref{eq:frequency}.

\emph{Recovering the empty columns.} Fix $0<\epsilon<1/8$. Let $Y$ contain the smallest $\lfloor\epsilon n\rfloor$ empty row numbers and put $J=[\min A,\max A]\cap\Z$. On the cyclic group define
\[
 F(x)=\frac1{|Y|}\sum_{y\in Y}
           \bigl(\ind_S(x+y)+\ind_D(x-y)\bigr).
\]
Every square of $A\times Y$ needs a diagonal, so $F\ge\ind_A$ on $J$. For $y\in Y$, consider the rectangle with horizontal span $J$, bottom $y$ and top $\max B$. Its boundary contains at least $2|A|+2|B|-2|Y|-4$ points of $A\times B$. Count one incidence for each occupied diagonal passing through a boundary point, counting each corner only once per diagonal. There are at most $2(|S|+|D|)$ incidences. Each boundary point receives at least the number required (one on $A\times B$, zero elsewhere). The excess on the bottom edge is therefore at most the excess on the full boundary. Averaging over $y\in Y$ gives
\begin{equation}\label{eq:edge-error}
 \sum_{x\in J}|F(x)-\ind_A(x)|\le2\epsilon n+o(n).
\end{equation}
In $\widehat F(\theta)$, the factors multiplying $\widehat{\ind_S}(\theta)$ and $\widehat{\ind_D}(\theta)$ both have absolute value $N|\widehat{\ind_Y}(\theta)|/|Y|$ by the average over shifts in $Y$. Write $O_\epsilon(1)$ for a bound independent of $n$ with $\epsilon$ fixed. Cauchy--Schwarz and Parseval's identity give
\[
 \sum_\theta|\widehat F(\theta)|
 \le \frac{N}{|Y|}\|\ind_Y\|_2
       \bigl(\|\ind_S\|_2+\|\ind_D\|_2\bigr)=O_\epsilon(1).
\]

Let $T_h f(x)=f(x+h)$ and $L_h f=2f-T_h f-T_{-h}f$. For $w=\ind_A$ we have $\Delta_h A/N=\langle w,L_h w\rangle$. Replacing the second occurrence of $w$ by $F$ costs $O(\epsilon+|h|/n)+o(1)$ by \eqref{eq:edge-error}. Indeed, only $J,J+h,J-h$ are sampled, and each translate adds at most $|h|$ points outside $J$, where $0\le F\le2$. Translation by $h$ multiplies the Fourier coefficient at $\theta$ by $e(h\theta)$, so $L_h$ multiplies it by $2-e(h\theta)-e(-h\theta)=|1-e(h\theta)|^2$. Thus $|\langle w,L_hF\rangle|$ is bounded by the maximum in \eqref{eq:frequency} times $\sum_\theta|\widehat F(\theta)|$. First let $n\to\infty$ with $\epsilon$ fixed, then let $\epsilon\downarrow0$. This proves $\Delta_h A=o(n)$. Interchanging rows and columns, with $D$ reflected, gives $\Delta_h B=o(n)$.

\emph{The diagonal labels.} Keep columns $x$ with $x,x-h,x+h\in A$ and rows $y$ with $y,y-h,y+h\in B$. At least $|A|-\Delta_h A$ columns and $|B|-\Delta_h B$ rows remain. Put $s=x+y$, $d=x-y$. All four squares in the following array require diagonal coverage.
\[
 \begin{array}{c|cc}
       & d-h & d+h\\ \hline
 s-h &(x-h,y)&(x,y-h)\\
 s+h &(x,y+h)&(x+h,y)
 \end{array}
\]
If either indicated sum is missing, both differences must be occupied. Thus the retained grid is covered by the sum labels in $(S-h)\cap(S+h)$ and the difference labels in $(D-h)\cap(D+h)$. Each intersection has size $|W|-\Delta_{2h}W/2$ for its family $W$. The boundary count gives
\[
 \tfrac12(\Delta_{2h}S+\Delta_{2h}D)
 \le \Delta_h A+\Delta_h B+|S|+|D|-|A|-|B|+2=o(n).
\]
Every multiple of $M$ is twice a multiple of $m$, as required.
\end{proof}

\subsection{Taking the limit}
\label{subsec:limit}

\begin{proof}[Proof of Lemma~\ref{lem:progressions}]
For all large $n$, the indicators in \eqref{eq:cells} vanish outside $K=[-2,3]$. For a uniform residue $i$ let $g_n=\ind_{W_{n,i}}$, extended by zero, and let $\tau_v g(t)=g(t+v)$. Shifting by whole cells gives
\[
 \E_i\left[\|\tau_{h/n}g_n-g_n\|_1\right]=\Delta_h W/n
 \qquad(M\mid h).
\]
A shift between successive whole-cell shifts splits each cell in two, so the integral interpolates linearly between its values at those shifts. Lemma~\ref{lem:step} therefore gives
\begin{equation}\label{eq:smalltranslations}
 \lim_{\delta\downarrow0}\limsup_{n\to\infty}
 \sup_{|v|\le\delta}\E\left[\|\tau_v g_n-g_n\|_1\right]=0 .
\end{equation}
Otherwise some $v_n\to0$ on a subsequence would give an adjacent cell shift $h$ with $|h|\le n|v_n|+M=o(n)$ and $\Delta_h W/n$ bounded away from zero.

Write $L^1(K)$ for the space of integrable functions on $K$, identifying functions that agree almost everywhere. The distributions of $g_n$ are \emph{tight} if, for every $\eta>0$, some compact subset of this space contains $g_n$ with probability at least $1-\eta$ for every $n$. To prove this, let $P_jg$ equal the average of $g$ on each of the $2^j$ equal parts of $K$. With part length $\lambda=|K|/2^j$, integration over pairs in each part bounds $\|g-P_jg\|_1$ by $\lambda^{-1}\int_{-\lambda}^{\lambda}\|\tau_vg-g\|_1\,dv$. Equation~\eqref{eq:smalltranslations} controls large $n$, and for each earlier $n$ the expected translation error tends to zero with the shift. Thus $\sup_n\E\left[\|g_n-P_jg_n\|_1\right]\to0$ as $j\to\infty$.

Given $\eta>0$, choose levels $j_r$ with expected errors at most $\eta 2^{-2r}$ for $r\ge1$. By Markov's inequality, with probability at least $1-\eta$ all errors are at most $2^{-r}$. These bounds define a closed set of functions $0\le g\le1$. At level $j_r$ they lie within $2^{-r}$ of a compact cube of step functions. Thus finitely many $L^1$ balls of any prescribed radius cover the set, which is compact by completeness. Choose such a compact set for each indicator with error probability $\eta/4$. The product contains the quadruple with probability at least $1-\eta$, so Prokhorov's theorem gives a subsequential joint limit \cite[Theorem~5.1]{billingsley}.

Indicators form a closed subset of $L^1(K)$, since an $L^1$-convergent sequence has an almost everywhere convergent subsequence. Thus the limits are indicators. Length is continuous, so Lemma~\ref{lem:balance} gives length $1/2$ almost surely for each. Pairwise independence of $I,J,I+J$ passes to the first three limits by testing products of bounded continuous functions.

It remains to pass the covering condition to the limit. Consider a product of cells with left endpoints $x/n$ and $y/n$. At the corresponding board square $(x,y)$, either $s=x+y\in S$ or $d=x-y\in D$. Inside the product of cells, the real sum can enter the next sum cell and the real difference can enter the preceding difference cell. An uncovered point therefore requires $s\in S,\ s+M\notin S$ or $d\in D,\ d-M\notin D$. Each exceptional label arises from at most $n$ pairs of left endpoints. Each pair has cell area $(M/n)^2$ and is sampled with probability $1/M^2$. The expected uncovered area is at most $(\Delta_M S+\Delta_M D)/n=o(1)$.

On these bounded supports the uncovered area is continuous in the four $L^1$ indicators. Its integrand on $K^2$ is $\ind_E(x)\ind_F(y)(1-\ind_U(x+y))(1-\ind_V(x-y))$. Changing one indicator changes the integral by at most $|K|$ times its $L^1$ change, by Fubini's theorem. The limiting area is nonnegative and has expectation zero. This proves \eqref{eq:cover}.
\end{proof}

\clearpage
\pdfbookmark[1]{References}{paperreferences}

\end{document}